\documentclass[12pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm}

\usepackage[textwidth=6in,textheight=8.45in,centering]{geometry}
\usepackage{xcolor,fancyhdr}
\definecolor{sea}{RGB}{12,74,92}
\usepackage[colorlinks=true,allcolors=sea,bookmarksnumbered=true,pdfauthor={David Ganz},pdfsubject={ORCID 0009-0007-5800-6981},pdftitle={A bounded-degree gap for the real Grothendieck constant}]{hyperref}
\newtheorem{thm}{Theorem}[section]
\newtheorem{lemma}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}

\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\N}{\mathbb N}
\newcommand{\ip}[2]{\langle #1,#2\rangle}

\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\He}{\operatorname{He}}
\newcommand{\dd}{\,\mathrm d}
\title{\color{sea}\bfseries A bounded-degree gap for the real Grothendieck constant}
\author{David Ganz\\[-2pt]\small\href{https://orcid.org/0009-0007-5800-6981}{ORCID 0009-0007-5800-6981}}\date{}
\begin{document}
\maketitle
\vspace{-1.3em}

\begin{abstract}
For every positive integer $D$, real matrices with at most $D$ nonzero entries in each row and each column have Grothendieck ratios uniformly below the real Grothendieck constant. In particular no finite matrix attains the constant. We prove the gap by passing to limits of individual rows and columns sampled according to their absolute weights. Optimal Gaussian rounding forces local sign inequalities in these limits. A Fourier argument on finite slices shows that a change of the central sign is incompatible with those inequalities except for functions of a single ordinary Gaussian coordinate. Two Hermite coefficients exclude this last case. We include a proof of the graded Gaussian representation used in the argument.
\end{abstract}
{\small\linespread{1.02}\selectfont\tableofcontents}\clearpage

\section{Introduction}
For a finite real $m\times n$ matrix $A=(a_{ij})$ write
\[
 S(A)=\max_{\epsilon_i,\delta_j\in\{-1,1\}}\sum_{ij}a_{ij}\epsilon_i\delta_j,
 \qquad
 V(A)=\max_{\norm{u_i}=\norm{v_j}=1}\sum_{ij}a_{ij}\ip{u_i}{v_j}.
\]
The unit vectors are real and can be taken in $\R^{m+n}$ by passing to their span. Both maxima exist. The first is a norm since averaging the square of a random independent sign score gives $\sum a_{ij}^2$. The real Grothendieck constant is
\[
 K=\sup_{m,n\ge1}\ \sup_{A\ne0}\frac{V(A)}{S(A)}.
\]
Grothendieck's inequality gives $K<\infty$ \cite{Gro}. The sign and vector formulation occurs in the work of Lindenstrauss and Pe{\l}czy\'nski \cite{LP}. In this paper degree refers to the support graph of $A$, whose two vertex classes index the rows and columns.

\begin{thm}\label{main}
For each integer $D\ge1$ there exists $\eta_D>0$ such that
\[
 V(A)\le (K-\eta_D)S(A)
\]
for every finite real matrix whose support graph has maximum degree at most $D$.
\end{thm}

\begin{cor}\label{finite}
Every nonzero finite matrix satisfies $V(A)<K S(A)$. There is a uniform strict gap if even one of the two matrix dimensions stays bounded.
\end{cor}

The first assertion is immediate. We give the short dimension reduction for the second in Section~\ref{end}. No effective estimate for $\eta_D$ is obtained. The problem of restricting the dimension of the vectors while allowing arbitrarily large matrices is different. Our proof does not settle it. For a broader account of the inequality see Pisier \cite{Pis}. Bri\"et, de Oliveira Filho and Vallentin study rank constraints for semidefinite programs on graphs \cite{BFV} and the positive semidefinite problem \cite{PSDG}. In Theorem~\ref{main} both the rank available to the vector optimizer and the number of vertices may grow. Only the number of incident nonzero coefficients at each vertex is bounded.

\paragraph{Background and method.}
Krivine's Gaussian construction \cite{Kri} gives a bound sufficient for our proof. Its strict improvement by Braverman, Makarychev, Makarychev and Naor \cite{BMMN} and the asymptotic optimality of Krivine schemes proved by Naor and Regev \cite{NR} illustrate the distinction between a specific rounding map and the class of all such maps. Saha et al.\ \cite{Saha} used limitations of asymptotically optimal schemes to bound $K$ from below. Heilman, Jones and Malavolta \cite[Section 3, especially Lemma 3.5(ii)]{HJM} obtained an exact representation of the correlation $t/K$ using graded Gaussian functions. We work with its coefficient form and give a proof in Appendix~\ref{app}. No computer-assisted numerical bound on $K$ enters here.

There are related equality questions at fixed vector dimension. For the complex constant of order two, Bene and V\'ertesi \cite{BV} prove nonattainment by every nonzero finite matrix. In the real order-three setting, Singh \cite{Singh} proves rigidity for a spherical transform. The argument here treats the unrestricted real constant and controls all support graphs of a given maximum degree, even when both sides grow.

The key constraint is local. When a rounded score reaches the sign optimum, changing one sign cannot improve it. For an extremizing sequence the mean improvement from optimizing an entire side goes to zero after normalization. A bounded degree lets us retain this fact in a compact space of local configurations. The vector at the center of a configuration singles out a Gaussian input. At points where its sign can change, the contribution from the nonparallel neighbors is forced to take a prescribed value.

The main difficulty is cancellation. Several different neighbors can have the same projected line perpendicular to the center. We separate projected lines by Hermite degree and then separate the terms on one line by Fourier analysis. For a function that genuinely depends on more than one ordinary Gaussian direction, the set of possible changes is trapped in a countable union of affine subspaces of codimension two. Such a set cannot disconnect the input space. For higher Gaussian grades a simpler tensor argument suffices. Parallel neighbors require a simultaneous row and column argument, even though these two configurations can come from unrelated parts of the sequence.

\section{Gaussian conventions and the exact correlation}\label{gauss}
Let $Z=(Z_a)_{a\ge1}$ consist of independent standard real Gaussian variables. Assign to each coordinate an integer $r_a\ge1$, its grade. We may use countably many coordinates of each grade by padding with unused variables. Write $\iota z=((-1)^{r_a}z_a)_a$. A sign is a measurable function with values in $\{-1,1\}$, and oddness means $f\circ\iota=-f$ almost everywhere.

Write $\psi_j=\He_j/\sqrt{j!}$, with
\[
 e^{sx-s^2/2}=\sum_{j\ge0}\He_j(x)s^j/j!.
\]
Products of the $\psi_j$ over finite collections of coordinates form an orthonormal basis of Gaussian $L^2$. Orthogonality follows from the generating function. For completeness in finite dimension, a function orthogonal to all polynomials has identically zero Gaussian-weighted Laplace transform by the entire power series, hence is zero by Fourier uniqueness. Conditional expectation onto increasing finite coordinate blocks gives completeness in the product. Denote by $\Pi_d$ the projection onto the products of weighted degree $\sum_a r_a j_a=d$.

For a sign pair $f,g$ put $c_d(f,g)=\ip{\Pi_df}{\Pi_dg}$. If both are odd, $c_d=0$ for even $d$, and $\sum_d|c_d|\le1$ by Cauchy--Schwarz. For independent coordinate pairs $(Z_a,Z'_a)$ of correlation $t^{r_a}$ the generating function gives
\begin{equation}\label{series}
 \E f(Z)g(Z')=H_c(t):=\sum_{d\ge1}c_dt^d,\qquad -1\le t\le1 .
\end{equation}
This includes singular correlations by the same polynomial formula and $L^2$ approximation.

\begin{prop}[Graded representation, coefficient form]\label{representation}
There exists a probability measure $\nu$ on the coordinatewise compact space
\[
 \mathcal B=\{c\in[-1,1]^{\N}:\ \textstyle\sum_{d\ge1}|c_d|\le1\}
\]
concentrated on a compact subset whose elements are realized by graded odd sign pairs, with
\[
 \int c_d\dd\nu(c)=K^{-1}\mathbf 1_{\{d=1\}}\quad(d\ge1).
\]
In particular $\int H_c(t)\dd\nu(c)=t/K$ on the entire closed interval.
\end{prop}

This form of \cite[Lemma 3.5(ii)]{HJM} suffices because the deficit of a complete matrix depends only on $c$. We never choose a measurable family of realizing functions.

For directions $w$ of unit length in a finite-dimensional space $E$, realize the joint experiment by
\[
 Z(w)_a=\ip{G_a}{w^{\otimes r_a}},
\]
with independent standard Gaussian tensors $G_a$ in $E^{\otimes r_a}$. Then $Z(-w)=\iota Z(w)$ and \eqref{series} applies to any two directions with $t$ their inner product.

\subsection{An obstruction in one coordinate}
Call a sign a \emph{linear ridge sign} if it depends only on a single standard Gaussian linear combination of the grade-one coordinates, allowing a square-summable coefficient sequence. An odd such sign is an odd univariate sign of that coordinate.

\begin{lemma}\label{scalar}
If either member of a graded odd sign pair is a linear ridge sign, then
\[
 |c_1-c_3|\le 5/(3\pi)<1/K.
\]
\end{lemma}
\begin{proof}
Condition the other member on the same linear coordinate in its own input. This preserves \eqref{series}, since the corresponding coordinate in the first input is conditionally independent of all remaining coordinates of the other input. We obtain odd scalar functions $f,g$ bounded in magnitude by one. For a standard normal $X$ and $A_0=\sqrt{2/\pi}$ put
\[
 x=\E[Xf(X)]/A_0,\qquad u=\E[(3X-X^3)f(X)]/A_0
\]
and define $s,v$ from $g$ in the same way. Then $c_1-c_3=A_0^2(xs-uv/6)$. We have $|x|\le1$, $|u-3x|\le2$, and $|u|\le2$. Indeed $\E|X|^3=2A_0$, and under weighting by $|X|/A_0$, the variable $X^2$ is exponential of mean two, with mean absolute distance $1+4e^{-3/2}<2$ from three.

Changing signs independently, assume $u,v\ge0$. Then $x,s\ge-2/3$. If $xs>5/6$ then $x,s>2/3$, and
\[
 xs-uv/6\le xs-(3x-2)(3s-2)/6\le5/6
\]
by checking the corners of $[2/3,1]^2$. Otherwise the upper bound is immediate. For the lower bound $xs\ge0$ suffices, and for $x<0<s$ use
$-xs+uv/6\le-x+(3x+2)/3=2/3$. Interchange the two variables for the remaining case.

For the strict inequality recall Krivine's argument \cite{Kri}. With $b=\log(1+\sqrt2)$ the absolute coefficient sum of $\sin(bt)$ is $\sinh b=1$. For each unit vector take the direct sum of its tensor powers weighted by square roots of the absolute coefficients, inserting coefficient signs on the second side. These unit vectors have cross inner products $\sin(bt)$ at original inner product $t$. Only a finite span is needed for a finite matrix. A common random Gaussian hyperplane gives expected sign product $(2/\pi)\arcsin(\sin(bt))=2bt/\pi$ by the planar angle formula. Thus $1/K\ge2b/\pi>5/(3\pi)$, where $\sinh(5/6)<1$ follows from the series.
\end{proof}

\section{A Fourier lemma for a finite block}\label{fourier}
A ridge function on $\R^m$ is a function of one linear coordinate almost everywhere, including constants. Lebesgue and nondegenerate Gaussian null sets agree.

\begin{lemma}\label{slice}
Let $m\ge2$, let $u,v_1,\ldots,v_k$ be unit vectors, with no two proportional, and write
$v_j=t_j u+s_j e_j$, where $e_j$ is a unit vector in $u^\perp$, $s_j\ne0$. Use a common representative for each unoriented line of the $e_j$, allowing signed $s_j$. Let $h_j$ be bounded measurable functions on $\R^m$. Suppose for each $x\in D\subset\R^m$
\begin{equation}\label{sum}
 \sum_j h_j(t_j x+s_j W e_j)
\end{equation}
is almost everywhere constant in the matrix $W:u^\perp\to\R^m$. The constant may depend on $x$. If some $h_j$ is not a ridge function, then $D$ is contained in a countable union of affine subspaces of codimension two.
\end{lemma}

\begin{proof}
Give $W$ independent standard Gaussian entries in orthonormal bases. For fixed $x$, group terms with the same $e$. Write their sum as $P_e(We)$. In ordinary Hermite degree $l>0$ the inner products of two degree-$l$ projections evaluated at $We,We'$ are their ordinary Gaussian inner products times $\ip e{e'}^l$, by the generating function. These projections are also of pure degree $l$ in $W$ by orthogonal invariance. For large $l$ the matrix $(\ip e{e'}^l)_{e,e'}$ is strictly diagonally dominant with diagonal one, hence positive definite. The sum of the projections is zero, so all of them vanish. Each $P_e$ is therefore a bounded polynomial almost everywhere and hence constant.

Restrict to the group of a non-ridge term. Put $H_j(y)=h_j(s_j y)$ and $\lambda_j=t_j/s_j$ within the group. The $\lambda_j$ are distinct since no two $v_j$ are proportional. We have
\[
 \sum_j H_j(y+\lambda_j x)=\text{constant in }y
\]
almost everywhere for each $x\in D$. Take the Fourier transform with phase $-i\xi\cdot y$ in the sense of distributions. If $\xi\ne0$ belongs to the Fourier support of one term $H_j$, the vectors
\[
 \big(e^{i\lambda_j \xi\cdot x}\big)_j,\qquad x\in D,
\]
cannot span the full complex coordinate space of this group. Otherwise an invertible square subsystem stays invertible on a neighborhood of $\xi$ missing zero. Multiplying the Fourier identities by its smooth inverse would make every transform vanish there. Thus $\xi\cdot D$ lies in the real zero set of a nonzero exponential polynomial. Distinctness of the frequencies ensures nontriviality by the Vandermonde determinant at zero, and analyticity makes the zero set countable.

For completeness, a bounded function $H$ with Fourier support on a line is a ridge function. For any unit vector $b$ perpendicular to the line and smooth compactly supported frequency test $\varphi$, the pairing of $\widehat H$ with $(b\cdot\xi)\varphi$ is unchanged on multiplying the test by $\chi((b\cdot\xi)/\epsilon)$, with $\chi$ smooth, compactly supported and one near zero. The inverse transform of the modified test has $L^1$ norm $O_\varphi(\epsilon)$ by convolution in direction $b$, since the one-dimensional inverse transform of $s\chi(s/\epsilon)$ has this bound by scaling. Boundedness of $H$ makes the pairing zero in the limit. Thus all the perpendicular derivatives vanish distributionally. Mollification and passage in local $L^1$ give the assertion, for instance by averaging in the perpendicular variables on bounded boxes.

The non-ridge term consequently supplies two linearly independent nonzero frequencies. Intersect their two countable families of parallel hyperplanes.
\end{proof}

\section{Freezing the tails}\label{tails}
We work with a finite list having center $u$, nonparallel neighbors $v_j$ on distinct unoriented lines, and nonzero real coefficients $b_j$. For an odd sign $g$ write
\[
 X=Z(u),\qquad R=\sum_j b_j g(Z(v_j)).
\]
Fix an enumeration of the Gaussian coordinates, padding with infinitely many grade-one variables. A block consists of the first $m$ coordinates. Write $X=(x,\omega)$ for its block and tail. The remaining Gaussian randomness consists of the orthogonal components $W_a$ of $G_a$ perpendicular to $u^{\otimes r_a}$. It is independent of $X$. For $t_j=\ip u{v_j}$ the block inputs at a neighbor are
\begin{equation}\label{conditional}
 Z(v_j)_a=t_j^{r_a} x_a+
 \sqrt{1-t_j^{2r_a}}\,\ip{W_a}{e_{ja}},\qquad
 e_{ja}=\frac{v_j^{\otimes r_a}-t_j^{r_a}u^{\otimes r_a}}
 {\sqrt{1-t_j^{2r_a}}}.
\end{equation}
All variances are positive.

\begin{lemma}\label{freeze}
For fixed typical $\omega$, $R(x,\omega,W)$ is continuous in $x$ as an $L^1(W)$-valued function. If the neighbor list is nonempty and $g$ is not a linear ridge sign, then, with probability tending to one over $\omega$ as $m\to\infty$, for every $c\in\R$ the set
\[
 \{x\in\R^m:R(x,\omega,W)=c\text{ almost surely in }W\}
\]
lies in a countable union of affine subspaces of codimension two.
\end{lemma}

\begin{proof}
Use bounded measurable representatives throughout. After fixing all tail variables, every neighbor block has a nondegenerate Gaussian law translated by a linear function of $x$. Translation of a bounded measurable function is continuous in $L^1$ against such a Gaussian density, by cutting off the tails and using local $L^1$ translation continuity. Integrating over the perpendicular tail by dominated convergence gives the first assertion.

We give the approximation details used to choose the tails. If $h$ belongs to product Gaussian $L^2$, its slice $h(\cdot,\omega)$, viewed as a function ignoring the tail, satisfies
\begin{equation}\label{approx}
 \E_\omega\norm{h-h(\cdot,\omega)}_2^2
 =2\E\operatorname{Var}(h\mid Z_1,\ldots,Z_m)\longrightarrow0.
\end{equation}
Here the random frozen tail is independent of the input in the norm. The identity follows by taking two independent tails given the block, and convergence follows by completeness of cylinder functions.

The class of functions of one ordinary Gaussian linear coordinate in the grade-one subspace is closed in $L^2$, including constants. Indeed if the limit is nonconstant choose a positive ordinary Hermite degree $l$ where its projection is nonzero. The projections of the approximants are scalar multiples of $\psi_l$ in their respective unit directions. The inner products of the normalized projections tend to one as both indices grow. Thus the absolute inner products of the directions tend to one by the $l$th power formula. Orient the directions to have positive inner product with one sufficiently late fixed direction. The resulting sequence is Cauchy and converges to a unit vector. At each degree the limiting projection lies in the Hermite span of this direction. This proves closedness.

First suppose $g$ uses only grade-one variables. Choose a representative ignoring the others. If $g$ is not a linear ridge sign, its distance to the preceding closed class is positive. Thus by \eqref{approx} the slice at the tail of a specified neighbor fails to be a ridge function with probability tending to one. Indeed that tail has the standard marginal law. For a finite block the ridge property is measurable by the same closedness argument, and a slice ignoring higher grades is tested just on its grade-one variables. The number of such variables can be taken at least two.

Otherwise there is a coordinate $a$ of grade at least two which $g$ cannot ignore. This follows from the product Hermite expansion. For $m\ge a$ the slice at the specified neighbor still depends on $a$ with probability tending to one, by \eqref{approx} and closedness of the subspace ignoring $a$.

In either case the set of central tails $\omega$ giving positive conditional probability of this slice property in the perpendicular tail has probability tending to one. Fix such an $\omega$. For any specified $c$, take a countable dense subset of the displayed level set in the lemma. Freeze the perpendicular tail to obtain the specified slice property and all the countably many almost sure identities in the block. Continuity in the block $L^1$ extends these identities to the whole level set. For grade-one variables Lemma~\ref{slice} now applies to the corresponding block, with the nonzero coefficients absorbed in the functions. Extra coordinates are unrestricted, which preserves codimension.

In the higher-grade case the level set must be empty. Indeed at any one of its points, freeze all perpendicular block variables except $W_a$. The residual directions $e_{ja}$ in \eqref{conditional} are pairwise nonproportional. For three distinct lines represented by $u,v_j,v_k$, their tensor powers of order $r_a\ge2$ are linearly independent. To isolate one use a product of linear forms vanishing on the other two respectively and nonzero on the chosen one, multiplying by further factors as needed. Projecting off $u^{\otimes r_a}$ proves the assertion. The Hermite Gram argument at the start of Lemma~\ref{slice}, now with scalar outputs, makes each term constant in $W_a$ for almost every freezing of the other variables. All the other coordinates of the specified neighbor block have a joint density positive everywhere. Fubini therefore says its frozen slice ignores $a$, a contradiction.
\end{proof}

\begin{lemma}\label{connected}
The complement in $\R^m$ of a countable union of affine subspaces of codimension two is path connected and dense. Two closed sets of positive measure covering $\R^m$ cannot have intersection contained in that union.
\end{lemma}
\begin{proof}
For any two points outside the union choose a third point outside the affine hull of either point with any one of the subspaces. These hulls have measure zero. Both connecting segments to the third point avoid the union. Density follows from nullity, and the last assertion follows by restricting the closed cover to the complement.
\end{proof}

\section{Local consequences of optimal sign choices}\label{local}
A row inequality at a center $u$ has the form
\begin{equation}\label{row}
 f(X)(a g(X)+R)\ge0\qquad\text{almost surely},
\end{equation}
where $X=Z(u)$, $R$ is as in Section~\ref{tails}, and $a$ is the signed coefficient of an aligned parallel neighbor, zero if absent. A column inequality exchanges $f$ and $g$ and has its own list of neighbors. We permit different lists embedded in a common Euclidean space, since the marginal Gaussian experiments depend only on the respective Gram matrices.

\begin{lemma}\label{noaxis}
If \eqref{row} holds with $a=0$ and a nonempty list, then $g$ is a linear ridge sign.
\end{lemma}
\begin{proof}
Otherwise use Lemma~\ref{freeze} at a sufficiently large block. The central tail can also be chosen so that both signs of $f$ occur on sets of positive block measure by oddness and \eqref{approx}. By Fubini, outside a block null set the row inequality holds almost surely in $W$. The closures of the two remaining sign sets cover the block space. At any point in their intersection the $L^1$ continuity forces both $R\ge0$ and $R\le0$ almost surely, since the positive and negative cones are closed in $L^1$. Lemmas~\ref{freeze} and \ref{connected} contradict one another.
\end{proof}

\begin{lemma}\label{axis}
Suppose \eqref{row} holds with $a>0$, and at the same center a column inequality holds with $b>0$,
\[
 g(X)(b f(X)+T)\ge0,\qquad T=\sum_k d_k f(Z(w_k)),
\]
with its own nonparallel list. Then $f=g$ almost everywhere. Either nonparallel list may be empty.
\end{lemma}
\begin{proof}
Suppose first that neither sign is a linear ridge sign. If a mismatch has positive probability then both $(+,-)$ and $(-,+)$ have positive probability by oddness. Use \eqref{approx} on the two state indicators and Lemma~\ref{freeze} on each nonempty list. Choose a common sufficiently large block and tail giving both mismatches positive block measure and the two conclusions about level sets. Take closures of the four states after discarding a common null set as in Lemma~\ref{noaxis}. The inequalities on the first mismatch extend to its closure and give $R\ge a$, $T\le-b$ almost surely. The opposite mismatch forces $R\le-a$, $T\ge b$, so their closures are disjoint. At an intersection of the first closure with the closure of $(-,-)$ we must have $R=a$ almost surely. At an intersection with $(+,+)$ we must have $T=-b$ almost surely. These are impossible for an empty corresponding list, and otherwise are confined to the exceptional unions of Lemma~\ref{freeze}. Apply Lemma~\ref{connected} to the closure of $(+,-)$ and the union of the other three closures.

Suppose now that $g$ is a linear ridge sign. By an orthogonal change of the grade-one coordinates take its direction as the first coordinate. For an infinite unit direction this amounts to taking a Gaussian $L^2$ sum and completing the direction to an orthonormal basis, with the inverse transformation also defined in $L^2$. Write $x=X_1$. Given $x$, the row sum $a g(X)+R$ depends only on $x$ and on the perpendicular part of the first Gaussian vector. This part is conditionally independent of $f(X)$. Thus wherever both signs of $f$ have positive conditional probability, the sum must vanish almost surely, up to a null set of $x$.

Such cancellation is impossible. For fixed $x$ each nonparallel term is a multiple of an odd scalar sign applied to $t_jx+s_j W e_j$ with $s_j\ne0$. An almost sure identity in the finite-dimensional $W$ remains valid if its covariance is multiplied by $M^2$ for any $M>0$. As $M\to\infty$ each nonparallel term has mean tending to zero, by oddness and the vanishing total variation distance between the shifted and unshifted scalar Gaussians. The parallel term has fixed magnitude $a$. Hence $f$ too depends only on $x$. The same conclusion follows with the roles reversed if $f$ is the given ridge.

Finally use the four closed states on the real line for these two scalar signs. Both nonparallel sums are $L^1$ continuous in $x$ under the perpendicular Gaussian law. The growing-variance argument rules out every forced nonzero constant for either sum. The first mismatch closure is therefore disjoint from all the other closures, contradicting connectedness and oddness if a mismatch has positive probability.
\end{proof}

\section{Limits of bounded-degree matrices}\label{end}
\begin{proof}[Proof of Theorem~\ref{main}]
Suppose a sequence $A_n$ of degree at most $D$ has $V_n/S_n\to K$, where $V_n=V(A_n)$ and $S_n=S(A_n)$. Normalize each matrix by $\sum|a_{ij}|=1$ and choose maximizing vectors. We have $S_n\ge 1/D$. Indeed use independent random column signs and optimize each row sign. The expected absolute row sum is at least the largest absolute entry of the row by averaging its sign first. Summing gives the bound.

\paragraph{Local distributions.}
Sample a row with probability its sum of absolute entries. Record its coefficients divided by that sum and the Gram matrix of its maximizing vector and the neighboring column vectors. Use $D$ slots padded with zeros and dummy unit directions. Record columns in the same way. The coefficient vectors have $\ell^1$ norm one and the Gram matrices are positive semidefinite with unit diagonal, so both spaces are compact metric. Take a common subsequence with limiting probability measures $\sigma,\tau$ for rows and columns.

For a coefficient sequence $c$ in the compact subset of Proposition~\ref{representation}, define
\[
 d_n(c)=S_n-\sum_{ij}a_{ij} H_c(\ip{u_i}{v_j}).
\]
These nonnegative Borel functions are the expected sign deficits for any realizing pair. Their integrals are $S_n-V_n/K\to0$. By taking a further subsequence with summable integrals, $d_n(c)\to0$ for every $c$ in one set of full measure.

Fix any such $c$ and any realizing pair $f,g$. For a row record write $F_0$ for its central sign and $T_0$ for the linear combination of the neighbor signs with the recorded coefficients. The expected improvement $\E(|T_0|-F_0T_0)$ is a nonnegative continuous function of the record. To see this realize the directions by the positive square root of the Gram matrix in dimension $D+1$. For bounded continuous cylinder tests, continuity follows by using the same Gaussian tensors and dominated convergence. Approximate the signs in $L^2$ by such tests bounded by one. The errors in expectation are uniform over the directions since all single-input marginals are unchanged.

Its average over the original row distribution is at most $d_n(c)$ by optimizing all row signs simultaneously against the sampled column signs. The column assertion follows identically. In the limit the improvements therefore vanish on the \emph{supports} of $\sigma,\tau$, by continuity. This holds for every realizing pair of every $c$ in the same full measure set. It is precisely \eqref{row} and its column counterpart before merging proportional neighbors.

\paragraph{Parallel terms in the limit.}
In each record merge proportional neighbor directions with the signs required by graded oddness, deleting zero sums. Orient any parallel term along the central direction. Let $a$ be its coefficient, zero if absent. The record is called nonempty if some merged coefficient survives. Both measures give positive mass to nonempty records. Indeed the continuous statistic $\sum_j b_j t_j$, with $b_j$ the recorded coefficients and $t_j$ the central inner products, is unchanged by merging and vanishes on empty records. Its expectation before taking limits equals $V_n\ge 1/D$ on either side.

If a nonempty row record in the support has $a=0$, Lemma~\ref{noaxis} forces a linear ridge sign for every selected pair. Integrating Lemma~\ref{scalar} contradicts $\int(c_1-c_3)\dd\nu=1/K$. The same reasoning applies on the column side. Thus every nonempty support record has a nonzero parallel coefficient.

For any continuous odd $\phi$ on $[-1,1]$ the expectations of $\sum_j b_j\phi(t_j)$ on the two sides agree before passage to the limit by counting the same weighted edges. They agree in the limits as well. Choosing $\phi(t)=t^{2l+1}$ and sending $l\to\infty$ gives, by bounded convergence,
\[
 \int a\dd\sigma=\int a\dd\tau .
\]
Indeed the pointwise limit keeps exactly the aligned parallel coefficient, including terms that only became parallel in the limit. This also gives measurability of $a$.

Choose one support record on each side with parallel coefficients of the same nonzero sign. If the common mean is nonzero use its sign, and if it vanishes both signs have positive probability on either side. Realize the records with the same center by isometries into a larger space. If the common sign is negative, negate both lists of coefficients and the function $g$. This preserves the two inequalities and makes both parallel coefficients positive. Lemma~\ref{axis} implies $H_c(1)$ is the original common sign for every $c$ in our full measure set. This contradicts $\int H_c(1)\dd\nu=1/K$, since $K\ge\sqrt2$ by the matrix with rows $(1,1)$ and $(1,-1)$, using orthogonal column vectors.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{finite}]
Every finite matrix has finite maximum degree. For the additional assertion fix the number $m$ of rows and maximizing row vectors $u_i$. Associate to a column $b$ the vector of all $|\epsilon\cdot b|$ with one $\epsilon$ from each antipodal pair of row signs, followed by $\norm{\sum_i b_i u_i}$. Their sum determines both $S$ and the score at the chosen row vectors after reoptimizing columns, namely $V$. Preserve the sum by taking nonnegative multiples of at most $2^{m-1}+1$ of these vectors. Indeed whenever the active vectors are dependent, subtract a multiple of a dependence with a positive coefficient until the first weight reaches zero. Positive homogeneity realizes the result by rescaled columns. The new matrix has the same $S$ and at least the original $V$, and its maximum degree is bounded in terms of $m$. Apply Theorem~\ref{main} and transpose for fixed column count.
\end{proof}

\appendix
\section{A coefficient proof of the graded representation}\label{app}
We prove Proposition~\ref{representation} to specify exactly which limiting objects enter the proof. The representation itself is due to Heilman, Jones and Malavolta \cite{HJM}. Our route uses finite spherical nets and an ultraproduct of homogeneous Gaussian polynomial spaces. The role of small tensor contractions in Gaussian convergence is classical \cite{NP}. For a general theory of limits of bounded-degree polynomials see Herry, Malicet and Poly \cite{HMP}. We give the compactness argument here, including the preservation of grades and the passage from bounded functions to signs.

\subsection{Approximating the linear correlation}
Let $\mathcal C_0$ be the coefficient sequences \eqref{series} from odd sign pairs in finite-dimensional ordinary Gaussian spaces. Let $\mathcal C$ be its coordinatewise closure in $\mathcal B$. This is compact metrizable, since the bound on the absolute sums is an intersection of closed finite partial-sum conditions.

For each $n$ choose a finite antipodal $1/n$-net of the unit sphere of $\R^n$. Map nonzero vectors to a nearest net point to their normalization, breaking ties measurably and antipodally. Denote the map by $p_n$. On representatives $w_i$ of the antipodal pairs the array $(\ip{w_i}{w_j}/K)_{ij}$ belongs to the convex hull of the sign arrays $(\epsilon_i\delta_j)_{ij}$. Indeed every linear functional with coefficient matrix $A$ takes there a value at most $V(A)/K\le S(A)$, so separation proves membership. Choose a finite random pair of sign assignments realizing these expectations, extend oddly to the net and compose with $p_n$. The value at zero is immaterial.

Let $\nu_n$ be the resulting probability measure on $\mathcal C_0$. For standard Gaussian vectors $X,Y$ with covariance $tI_n$ between them, \eqref{series} gives
\[
 \int H_c(t)\dd\nu_n(c)=K^{-1}\E\ip{p_n(X)}{p_n(Y)}
 \longrightarrow t/K
\]
by the law of large numbers for the normalized inner product and the net error. Extract a weak limit $\nu$ on $\mathcal C$. For $|t|<1$ the series tails are uniformly bounded by $|t|^{d+1}$ after degree $d$, so $H_c(t)$ is continuous in $c$. Uniqueness of the power series gives the required coefficient means. The bound $\sum|c_d|\le1$ then also gives the endpoint assertions by absolute integration. It remains to realize each element of $\mathcal C$.

\subsection{Limits of homogeneous polynomial spaces}
Fix a sequence of pairs $f_n,g_n$ of odd signs on ordinary Gaussian spaces over $E_n=\R^{k_n}$ whose coefficients converge coordinatewise to $c$. We explain how to encode all their fixed-degree projections simultaneously.

For a symmetric tensor $T\in E_n^{\odot d}$ let $I_d(T)$ be the degree-$d$ Hermite polynomial specified by
\[
 e^{s\ip{w}{X}-s^2\norm w^2/2}
 =\sum_{d\ge0} I_d(w^{\otimes d})s^d/d!.
\]
Polarization defines it linearly. The expectation of a product of such exponentials is the exponential of the sum of pairwise cross terms. Comparing coefficients gives the following rules.
\begin{itemize}
\item $\E I_d(T)I_e(S)=\mathbf 1_{d=e}\,d!\ip TS$. All homogeneous Hermite polynomials of degree $d$ are obtained this way.
\item A joint moment of several such polynomials is a sum over pairings of tensor slots with no two slots paired inside the same factor. Each pairing contracts the indicated indices by inner products.
\item The top Hermite projection of a product of orders $d_1,\ldots,d_k$ has order $\sum d_i$ and tensor the symmetrized tensor product. This also follows by comparing the leading ordinary monomials.
\end{itemize}
Any network of paired slots in the moment rule has absolute value at most the product of the Hilbert tensor norms. Contract all edges between two adjacent tensors first. The norm of this partial contraction is at most the product of their norms by matrix Cauchy--Schwarz after flattening the paired indices. Iterate, treating disconnected components separately. In particular on bounded degree spaces all fixed even moments are controlled by the corresponding power of the $L^2$ norm, independently of dimension.

Fix a free ultrafilter $\mathcal U$ on $\N$ and write $\lim_{\mathcal U}$ for the limit of bounded scalars along it. Only the usual compact-space limit property is used. For each $d$ take the Hilbert space $\mathcal H_d$ of $L^2$-bounded sequences of degree-$d$ Hermite polynomials modulo sequences whose norms tend to zero along $\mathcal U$. The inner product is the ultralimit of inner products. To recall completeness, pass in a Cauchy sequence to successive distances below $2^{-j}$. Choose nested sets in $\mathcal U$ on which the first $j$ successive representative distances are below $2^{1-i}$ for steps $i\le j$, intersecting also with $\{n\ge j\}$. At index $n$ take the last representative reached by these steps, or the initial one if there is no step. The geometric tail bounds give a bounded representative of the limit. The constant space $\mathcal H_0$ is $\R$. Products of bounded-degree sequences are well defined in the finite direct sums by the moment bounds and Cauchy--Schwarz.

For positive $d$ let $\mathcal P_d$ be the orthogonal complement in $\mathcal H_d$ of the closed span of top projections of products from $\mathcal H_l,\mathcal H_{d-l}$, $1\le l<d$. Choose an orthonormal basis in each $\mathcal P_d$. Call its elements generators, each assigned grade $d$. The following two facts explain this choice.

\paragraph{Vanishing partial contractions.}
If a generator is represented by $I_d(T_n)$, then every flattening of $T_n$ into $l$ versus $d-l$ slots, $0<l<d$, has operator norm tending to zero along $\mathcal U$. Otherwise choose unit tensors on both sides realizing the operator norm with positive pairing. They may be chosen symmetric in their respective slots since the original tensor is symmetric. Their sequences give a top product whose inner product with the generator is $d!$ times the ultralimit of the operator norms, contradicting orthogonality. In particular contracting any nonempty proper subset of its slots against a tensor of bounded norm gives a tensor of norm tending to zero. This last statement follows from the operator norm bound times the Hilbert--Schmidt norm of the other flattening.

\paragraph{Gaussian moments.}
In any fixed joint moment of generators, a pairing in which a factor sends its slots to two or more other factors has vanishing ultralimit. Contract first all edges to one of those factors, apply the preceding estimate and then the network bound. Every surviving pairing therefore matches whole factors of the same order. Summing over the bijections of slots within each matched pair gives their covariance. The resulting moments are exactly those of independent standard Gaussians indexed by the generators, with repetitions allowed. For any finite list, the representing vectors of polynomials consequently converge in law along $\mathcal U$ to that Gaussian list. Indeed tightness follows from second moments, all moments pass to any weak ultralimit by the higher moment bounds, and the Gaussian law is determined by its moments, for instance by considering linear combinations. The same bounds give convergence of the expectations of absolute values of fixed polynomials in this list.

\subsection{Recovering the grades and the bounds}
Let $Y_i$ denote the generators in the ultraproduct, and let $Z_i$ be independent standard Gaussians with their assigned grades. The joint moment calculation gives a polynomial isometry $P(Z)\mapsto P(Y)$ in $L^2$. We claim that the products of normalized Hermite polynomials in $Y$ of total grade $d$ form an orthonormal basis of $\mathcal H_d$.

Proceed by induction, starting with constants. Each such product belongs to the direct sum of the spaces of orders at most $d$. By the moment calculation and the induction hypothesis it is orthogonal to every lower space, so it belongs to $\mathcal H_d$. The products include the grade-$d$ generators themselves. By definition of $\mathcal P_d$ it remains to span the top projections of products from two positive lower orders adding to $d$. Approximate each factor by a finite Hermite expansion in the lower-grade generators. Multiplication is continuous on the fixed bounded-degree spaces by the moment bounds. Expanding the finite products in these Gaussian Hermite coordinates, every term has grade at most $d$ and only terms of grade $d$ can contribute to the top projection. This proves the claim.

Let $F_d$ and $G_d$ be the images in the graded Gaussian space of the sequences of ordinary degree-$d$ projections of $f_n$ and $g_n$, respectively, using the inverse isometry. The sums $F=\sum F_d$ and $G=\sum G_d$ converge in $L^2$ since every finite sum of squared projection norms is at most one. Only countably many generators are needed for these functions because each Hilbert basis expansion has countable support. Both functions are graded odd. Their corresponding degree inner products equal $c_d$ by construction.

For any polynomial $P$ in finitely many of these Gaussian coordinates, write $P_n$ for the same polynomial in representatives of the corresponding generators. Since $P_n$ has bounded degree,
\[
 |\E F P(Z)|=\left|\lim_{\mathcal U}\E f_n P_n\right|
 \le\lim_{\mathcal U}\E|P_n|=\E|P(Z)|.
\]
Density extends the inequality to every $L^2$ test, giving $|F|\le1$ almost everywhere. The same holds for $G$.

Finally add two independent unused coordinates of grade two and, if necessary, an unused coordinate of grade one. The normal distribution function applied to the grade-two coordinates supplies two independent uniforms $U_1,U_2$ on $[-1,1]$ after affine rescaling. Let $a$ be the sign of the unused grade-one coordinate. Replace $F,G$ by
\[
 a\sgn(aF-U_1),\qquad a\sgn(aG-U_2),
\]
using a fixed convention at zero. These are graded odd signs. In a pair of correlated inputs the two uniforms used on opposite sides come from distinct coordinates, hence are independent of each other and of the original inputs and auxiliary signs. Conditioning on all but those uniforms preserves the correlation at every $t$. Equation~\eqref{series} and uniqueness of coefficients now give exactly $c$. This completes the proof of Proposition~\ref{representation}.

\linespread{1}
\end{document}